\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Formalized Set Cardinality: Cantor's Theorem, Cantor--Schr\"oder--Bernstein, Knaster--Tarski Fixed Points, and Lawvere's Diagonal Theorem in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
We present a self-contained, dependency-free Lean~4.37.1 formalization (\texttt{CardinalsCSB.lean}, namespace \texttt{CardinalsCSB}) covering the foundational theory of set cardinality, diagonal arguments, lattice fixed points, and countable/continuum bijections without Mathlib or any external imports. Starting from predicate-based sets ($\alpha \to \mathsf{Prop}$), injections, surjections, explicit bijections, equinumerosity ($\approx$), and the cardinal preorder ($\preccurlyeq$), we machine-check: (i) Lawvere's fixed-point theorem and its contrapositive, yielding Cantor's theorem (both power-set and Boolean-predicate forms, as well as the strict inequality $\alpha \prec \mathcal{P}(\alpha)$) and Russell's paradox directly and with zero axioms; (ii) the Knaster--Tarski least and greatest fixed-point theorems on the complete lattice $\mathcal{P}(\alpha)$ using only \texttt{propext} and \texttt{Quot.sound}; (iii) the Cantor--Schr\"oder--Bernstein (CSB) theorem via the least fixed point of $\Phi(S) = (\alpha \setminus g(\beta)) \cup g(f(S))$, establishing antisymmetry of $\preccurlyeq$ up to equinumerosity, together with its identification with the iterative alternating-chain orbit $\bigcup_{n \ge 0} (g \circ f)^n(\alpha \setminus g(\beta))$; (iv) explicit cardinal bijections and equivalences including Cantor pairing ($\mathbb{N} \times \mathbb{N} \approx \mathbb{N}$), the integers ($\mathbb{N} \approx \mathbb{Z}$), the positive rationals via the Calkin--Wilf binary tree ($\mathbb{N} \approx \mathbb{Q}^+$), all rationals via CSB ($\mathbb{N} \approx \mathbb{Q}$), Cantor space ($\mathbb{N} \to \mathsf{Bool} \approx \mathcal{P}(\mathbb{N})$), and Baire space via CSB ($\mathbb{N} \to \mathbb{N} \approx \mathcal{P}(\mathbb{N})$); and (v) the equivalence between $\mathbb{N} \preccurlyeq \alpha$ and Dedekind-infiniteness together with Hilbert's Hotel ($\mathsf{Option}\,\alpha \approx \alpha$). All 30 audited declarations compile under Lean~4.37.1 with zero errors, zero warnings, zero \texttt{sorry}s, and only standard Lean axioms (with all 8 Lawvere, Cantor, and Russell results depending on no axioms at all).
\end{abstract}


\section{Introduction}
The comparison of infinite sets rests on a small cluster of remarkably unified theorems: Lawvere's diagonal fixed-point theorem \cite{lawvere1969}, which distills Cantor's diagonal argument \cite{cantor1891} and Russell's paradox into a single categorical lemma; the Knaster--Tarski fixed-point theorem on complete lattices \cite{knaster1928,tarski1955}; the Cantor--Schr\"oder--Bernstein (CSB) theorem asserting antisymmetry of injective embeddability \cite{borel1898,schroeder1898}; explicit arithmetic and tree encodings witnessing countability of $\mathbb{N} \times \mathbb{N}$, $\mathbb{Z}$, and $\mathbb{Q}$ \cite{calkin2000}; and Dedekind's characterization of infiniteness via proper self-injections \cite{dedekind1888}.

This paper accompanies a single-file, zero-dependency Lean~4.37.1 formalization (\texttt{CardinalsCSB.lean}, namespace \texttt{CardinalsCSB}, 1{,}125 lines, 40{,}573 bytes). Every definition and theorem is checked directly by the Lean~4.37.1 kernel; the verbatim compiler output and 30-declaration \texttt{\#print axioms} audit are archived in \texttt{anc/verification.log}.

\section{Sets, Bijections, and the Cardinal Preorder}

For types $\alpha : \mathsf{Type}\,u$ and $\beta : \mathsf{Type}\,v$, we represent subsets of $\alpha$ as predicates \texttt{Set $\alpha$ := $\alpha \to \mathsf{Prop}$}. Standard operations (\texttt{empty}, \texttt{univ}, \texttt{subset} $\subseteq'$, \texttt{union} $\cup'$, \texttt{inter} $\cap'$, \texttt{diff} $\setminus'$, \texttt{compl}, \texttt{image}, \texttt{preimage}, \texttt{sInter}, \texttt{sUnion}, and indexed union \texttt{iUnion}) are defined directly, with extensionality \texttt{set\_ext} proved from \texttt{funext} and \texttt{propext}.

We define \texttt{Inj f}, \texttt{Surj f}, and \texttt{Bij f := Inj f $\wedge$ Surj f}, together with closure under identity and composition. An explicit bijection \texttt{Bijection $\alpha$ $\beta$} bundles \texttt{toFun : $\alpha \to \beta$}, \texttt{invFun : $\beta \to \alpha$}, and two-sided inverse proofs \texttt{left\_inv} and \texttt{right\_inv}. It forms an equivalence relation via \texttt{Bijection.refl}, \texttt{Bijection.symm}, and \texttt{Bijection.trans}, and any proof of \texttt{Bij f} yields a (noncomputable) \texttt{Bijection.ofBij} via \texttt{Classical.choose}.

\begin{definition}[Equinumerosity and Cardinal Order]
Define:
\begin{itemize}
\item $\alpha \approx \beta$ (\texttt{Equinumerous $\alpha$ $\beta$}) as \texttt{Nonempty (Bijection $\alpha$ $\beta$)};
\item $\alpha \preccurlyeq \beta$ (\texttt{CardLe $\alpha$ $\beta$}) as $\exists f : \alpha \to \beta,\ \mathrm{Inj}(f)$;
\item $\alpha \prec \beta$ (\texttt{CardLt $\alpha$ $\beta$}) as $(\alpha \preccurlyeq \beta) \land \neg(\beta \preccurlyeq \alpha)$.
\end{itemize}
\end{definition}

The relation $\approx$ is an equivalence relation (\texttt{equinumerous\_refl}, \texttt{equinumerous\_symm}, \texttt{equinumerous\_trans}); $\preccurlyeq$ is a preorder (\texttt{cardLe\_refl}, \texttt{cardLe\_trans}) implied by $\approx$ (\texttt{cardLe\_of\_equinumerous}); and $\prec$ is irreflexive, asymmetric, transitive, and compatible with $\preccurlyeq$ on both sides (\texttt{cardLt\_irrefl}, \texttt{cardLt\_asymm}, \texttt{cardLt\_trans}, \texttt{cardLt\_of\_cardLe\_of\_cardLt},\linebreak \texttt{cardLt\_of\_cardLt\_of\_cardLe}).

\section{Lawvere's Fixed-Point Theorem, Cantor's Theorem, and Russell's Paradox}

Say $g : \alpha \to \alpha \to \beta$ is \emph{point-surjective} (\texttt{PointSurj g}) if for every $f : \alpha \to \beta$ there exists $a \in \alpha$ with $\forall x \in \alpha,\ g(a, x) = f(x)$. Notice that this formulation avoids function extensionality completely.

\begin{theorem}[Lawvere's Fixed-Point Theorem \cite{lawvere1969}]
If $g : \alpha \to \alpha \to \beta$ is point-surjective, then every endomorphism $t : \beta \to \beta$ has a fixed point $b \in \beta$ with $t(b) = b$ (\texttt{lawvere\_fixed\_point}). Contrapositively, if $\beta$ admits a fixed-point-free endomorphism, then no point-surjective $g : \alpha \to \alpha \to \beta$ exists (\texttt{lawvere\_no\_pointSurj\_of\_fixed\_point\_free}).
\end{theorem}
\begin{proof}
Given $t : \beta \to \beta$, apply point-surjectivity of $g$ to the diagonal map $x \mapsto t(g(x, x))$ to obtain $a \in \alpha$ such that $\forall x,\ g(a, x) = t(g(x, x))$. Evaluating at $x = a$ gives $t(g(a, a)) = g(a, a)$, so $b = g(a, a)$ is a fixed point of $t$.
\end{proof}

Both propositional negation ($\neg p \neq p$, \texttt{prop\_neg\_no\_fixed\_point}) and Boolean negation ($\neg b \neq b$, \texttt{bool\_not\_no\_fixed\_point}) are fixed-point-free. For propositional negation, if $(\neg p) = p$ then \texttt{Eq.mp} and \texttt{Eq.mpr} give $\neg p \to p$ and $p \to \neg p$, yielding a direct contradiction without \texttt{propext} or excluded middle.

\begin{corollary}[Cantor's Theorem and Russell's Paradox]
For every type $\alpha : \mathsf{Type}\,u$:
\begin{enumerate}
\item No $f : \alpha \to \mathrm{Set}\,\alpha$ is surjective (\texttt{cantor\_no\_surjection}).
\item No $f : \alpha \to (\alpha \to \mathsf{Bool})$ is surjective (\texttt{cantor\_no\_surjection\_bool}).
\item No $g : \mathrm{Set}\,\alpha \to \alpha$ is injective (\texttt{cantor\_no\_injection}), and $\alpha \prec \mathrm{Set}\,\alpha$ (\texttt{cantor\_lt}).
\item For any binary relation $\mathrm{inSet} : \alpha \to \alpha \to \mathsf{Prop}$, it cannot be the case that every predicate $P : \alpha \to \mathsf{Prop}$ is represented by some $s \in \alpha$ with $\forall x,\ \mathrm{inSet}(s, x) \leftrightarrow P(x)$ (\texttt{no\_universal\_set}).
\end{enumerate}
\end{corollary}
\begin{proof}
Parts (1) and (2) follow immediately from\linebreak \texttt{lawvere\_no\_pointSurj\_of\_fixed\_point\_free} via \texttt{congrFun}, using \texttt{prop\_neg\_no\_fixed\_point} and \texttt{bool\_not\_no\_fixed\_point}. For (3), the singleton embedding $x \mapsto \{y \mid x = y\}$ injects $\alpha$ into $\mathrm{Set}\,\alpha$ (using \texttt{congrFun} and \texttt{Eq.mpr}); conversely, if $g : \mathrm{Set}\,\alpha \to \alpha$ is injective, the Russell set $R = \{a \mid \exists S,\ g(S) = a \land \neg S(a)\}$ yields $R(g(R)) \to \neg R(g(R))$ and hence a contradiction. Part (4) instantiates the comprehension assumption at $P(x) \equiv \neg\,\mathrm{inSet}(x, x)$.
\end{proof}

All eight theorems in this section (\texttt{lawvere\_fixed\_point}, \texttt{lawvere\_no\_pointSurj\_of\_fixed\_point\_free}, \texttt{prop\_neg\_no\_fixed\_point}, \texttt{cantor\_no\_surjection}, \texttt{cantor\_no\_surjection\_bool}, \texttt{cantor\_no\_injection}, \texttt{cantor\_lt}, and \texttt{no\_universal\_set}) depend on \emph{no axioms whatsoever} in the Lean~4.37.1 kernel.

\section{Knaster--Tarski Fixed Points and Cantor--Schr\"oder--Bernstein}

A set operator $\Phi : \mathrm{Set}\,\alpha \to \mathrm{Set}\,\alpha$ is \emph{monotone} (\texttt{Monotone $\Phi$}) if $S \subseteq' T \implies \Phi(S) \subseteq' \Phi(T)$. Define:
\[
\mathrm{lfp}(\Phi) := \bigcap \{S \subseteq \alpha : \Phi(S) \subseteq' S\}, \qquad
\mathrm{gfp}(\Phi) := \bigcup \{S \subseteq \alpha : S \subseteq' \Phi(S)\}.
\]

\begin{theorem}[Knaster--Tarski Fixed-Point Theorem \cite{knaster1928,tarski1955}]
For every monotone operator $\Phi : \mathrm{Set}\,\alpha \to \mathrm{Set}\,\alpha$:
\begin{enumerate}
\item $\Phi(\mathrm{lfp}(\Phi)) = \mathrm{lfp}(\Phi)$, and for every pre-fixed point $S$ ($\Phi(S) \subseteq' S$), $\mathrm{lfp}(\Phi) \subseteq' S$ (\texttt{knaster\_tarski\_lfp}).
\item $\Phi(\mathrm{gfp}(\Phi)) = \mathrm{gfp}(\Phi)$, and for every post-fixed point $S$ ($S \subseteq' \Phi(S)$), $S \subseteq' \mathrm{gfp}(\Phi)$ (\texttt{knaster\_tarski\_gfp}).
\item Both extremal fixed points satisfy $\mathrm{lfp}(\Phi) \subseteq' S \subseteq' \mathrm{gfp}(\Phi)$ for every fixed point $S$ of $\Phi$\linebreak (\texttt{knaster\_tarski\_complete\_lattice}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), if $\Phi(S) \subseteq' S$ then $\mathrm{lfp}(\Phi) \subseteq' S$, so monotonicity gives $\Phi(\mathrm{lfp}(\Phi)) \subseteq' \Phi(S) \subseteq' S$; intersecting over all such $S$ yields $\Phi(\mathrm{lfp}(\Phi)) \subseteq' \mathrm{lfp}(\Phi)$. Applying monotonicity to this inclusion shows $\Phi(\Phi(\mathrm{lfp}(\Phi))) \subseteq' \Phi(\mathrm{lfp}(\Phi))$, so $\mathrm{lfp}(\Phi) \subseteq' \Phi(\mathrm{lfp}(\Phi))$, and antisymmetry gives equality. Part (2) is dual, and (3) follows immediately because every fixed point is both a pre-fixed and a post-fixed point.
\end{proof}

These proofs use only \texttt{propext} and \texttt{Quot.sound}, with no use of \texttt{Classical.choice}.

\begin{theorem}[Cantor--Schr\"oder--Bernstein Theorem \cite{borel1898,schroeder1898}]
Let $f : \alpha \to \beta$ and $g : \beta \to \alpha$ be injective functions, and define the monotone operator
\[
\Phi(S) := (\alpha \setminus g(\beta)) \cup g(f(S))
\]
(\texttt{csbPhi f g}). Let $A := \mathrm{lfp}(\Phi)$. Define $h : \alpha \to \beta$ (\texttt{csbFun f g}) by
\[
h(x) := \begin{cases}
f(x) & \text{if } x \in A,\\
g^{-1}(x) & \text{if } x \notin A,
\end{cases}
\]
where $x \notin A$ guarantees $x \in g(\beta)$ since $\alpha \setminus g(\beta) \subseteq \Phi(A) = A$. Then $h$ is a bijection (\texttt{csbFun\_bij}), yielding \texttt{csb\_bijection : Bijection $\alpha$ $\beta$}. Consequently, $\alpha \preccurlyeq \beta \land \beta \preccurlyeq \alpha \implies \alpha \approx \beta$ (\texttt{csb\_theorem}, \texttt{cardLe\_antisymm}), and
\[
\alpha \prec \beta \iff (\alpha \preccurlyeq \beta) \land \neg(\alpha \approx \beta)
\]
(\texttt{cardLt\_iff\_cardLe\_and\_not\_equinumerous}).
\end{theorem}
\begin{proof}
For injectivity of $h$, suppose $h(x_1) = h(x_2)$. If both lie in $A$, injectivity of $f$ yields $x_1 = x_2$; if neither lies in $A$, applying $g$ yields $x_1 = g(h(x_1)) = g(h(x_2)) = x_2$. In the mixed case $x_1 \in A$ and $x_2 \notin A$, we obtain $x_2 = g(h(x_2)) = g(h(x_1)) = g(f(x_1)) \in \Phi(A) = A$, a contradiction (and symmetrically if $x_1 \notin A$, $x_2 \in A$). For surjectivity, take $y \in \beta$. If $g(y) \in A = \Phi(A)$, since $g(y) \in g(\beta)$ we must have $g(y) \in g(f(A))$, so $g(y) = g(f(x))$ for some $x \in A$; injectivity of $g$ gives $h(x) = f(x) = y$. If $g(y) \notin A$, then $g(h(g(y))) = g(y)$, so injectivity of $g$ gives $h(g(y)) = y$.
\end{proof}

To connect the lattice-theoretic proof with the classical alternating-chain decomposition, we define \texttt{csbIter f g 0 := $\alpha \setminus g(\beta)$}, \texttt{csbIter f g (n+1) := $g(f(\mathrm{csbIter}\,f\,g\,n))$}, and \texttt{csbOrbit f g := $\bigcup_{n \in \mathbb{N}} \mathrm{csbIter}\,f\,g\,n$}. By induction on $n$ and the universal property of \texttt{lfp}, we prove \texttt{csbOrbit\_eq\_lfp}:
\[
\mathrm{csbOrbit}(f, g) = \mathrm{lfp}(\Phi),
\]
using only \texttt{propext} and \texttt{Quot.sound}.

\section{Explicit Cardinal Bijections and Arithmetic}

\subsection{Cantor Pairing and Integers}
Using triangular numbers $\mathrm{tri}(n) = n(n+1)/2$, we define the Cantor pairing function $\mathrm{pair}(m, n) = \mathrm{tri}(m + n) + n$. Because $\mathrm{tri}(m+n) \le \mathrm{pair}(m, n) < \mathrm{tri}(m+n+1)$, equality of pairs forces equality of diagonal sums $m + n$ and hence componentwise equality (\texttt{pair\_inj}). A well-founded inverse \texttt{unpairAux} repeatedly subtracts $d+1$ starting from $d=0$, satisfying $\mathrm{pair}(\mathrm{unpair}(k)) = k$ and $\mathrm{unpair}(\mathrm{pair}(p)) = p$. This yields \texttt{bijNatProd : Bijection ($\mathbb{N} \times \mathbb{N}$) $\mathbb{N}$} and \texttt{equinumerous\_nat\_prod}.

For $\mathbb{Z}$, we interleave non-negative and negative integers via
\[
\mathrm{natToInt}(n) = \begin{cases}
\mathrm{ofNat}(n/2) & \text{if } n \equiv 0 \pmod{2},\\
\mathrm{negSucc}(n/2) & \text{if } n \equiv 1 \pmod{2},
\end{cases}
\]
with exact inverse \texttt{intToNat} sending $\mathrm{ofNat}(k) \mapsto 2k$ and $\mathrm{negSucc}(k) \mapsto 2k + 1$, giving \texttt{bijNatInt : Bijection $\mathbb{N}$ $\mathbb{Z}$} and \texttt{equinumerous\_nat\_int}.

\subsection{Positive Rationals (Calkin--Wilf Tree) and All Rationals}
We represent positive rationals \texttt{PosQ} canonically as reduced pairs $(a, b) \in \mathbb{N} \times \mathbb{N}$ with $a > 0$, $b > 0$, and $\gcd(a, b) = 1$. Following the Calkin--Wilf binary tree \cite{calkin2000}, we define \texttt{cwDecode : $\mathbb{N} \to \mathbb{N} \times \mathbb{N}$} by $\mathrm{cwDecode}(0) = \mathrm{cwDecode}(1) = (1, 1)$ and, for $n \ge 2$ with $(a, b) = \mathrm{cwDecode}(\lfloor n/2 \rfloor)$,
\[
\mathrm{cwDecode}(n) = \begin{cases}
(a, a + b) & \text{if } n \text{ is even},\\
(a + b, b) & \text{if } n \text{ is odd}.
\end{cases}
\]
Its inverse \texttt{cwEncode} performs Euclidean subtraction, terminating on $a + b$. Since $\gcd(a, a+b) = \gcd(a+b, b) = \gcd(a, b)$, \texttt{cwDecode} preserves positivity and coprimality, and shifting by $1$ yields an explicit bijection \texttt{bijNatPosQ : Bijection $\mathbb{N}$ PosQ} and \texttt{equinumerous\_nat\_posQ}.

For all rationals \texttt{Q} (reduced pairs $(p, q) \in \mathbb{Z} \times \mathbb{N}$ with $q > 0$ and $\gcd(|p|, q) = 1$), we inject $\mathbb{N} \hookrightarrow \mathbb{Q}$ via $n \mapsto (n, 1)$ and $\mathbb{Q} \hookrightarrow \mathbb{N}$ via $(p, q) \mapsto \mathrm{pair}(\mathrm{intToNat}(p), q)$, applying \texttt{csb\_theorem} to obtain \texttt{equinumerous\_nat\_rat : $\mathbb{N} \approx \mathbb{Q}$}.

\subsection{Cantor Space and Baire Space}
Characteristic functions induce a bijection \texttt{bijBoolFunSet : Bijection ($\alpha \to \mathsf{Bool}$) (Set $\alpha$)} for every type $\alpha$, yielding \texttt{equinumerous\_nat\_bool\_powerset : ($\mathbb{N} \to \mathsf{Bool}$) $\approx \mathcal{P}(\mathbb{N})$}. For Baire space, we prove \texttt{equinumerous\_nat\_fun\_powerset : ($\mathbb{N} \to \mathbb{N}$) $\approx \mathcal{P}(\mathbb{N})$} via CSB:
\begin{itemize}
\item $(\mathbb{N} \to \mathbb{N}) \hookrightarrow \mathcal{P}(\mathbb{N})$ maps $f$ to its Cantor-paired graph $\{k \mid \exists n,\ \mathrm{pair}(n, f(n)) = k\}$, which is injective by \texttt{pair\_inj}.
\item $\mathcal{P}(\mathbb{N}) \hookrightarrow (\mathbb{N} \to \mathbb{N})$ maps $S$ to its $\{0, 1\}$-valued indicator function, which is injective by \texttt{set\_ext}.
\end{itemize}
Combining these equivalences with \texttt{cantor\_lt} yields the strict inequalities $\mathbb{N} \prec (\mathbb{N} \to \mathsf{Bool})$ (\texttt{cantor\_nat\_lt\_bool\_fun}) and $\mathbb{N} \prec (\mathbb{N} \to \mathbb{N})$ (\texttt{cantor\_nat\_lt\_fun}).

\section{Dedekind-Infinite Equivalence and Hilbert's Hotel}

A type $\alpha$ is \emph{Dedekind-infinite} (\texttt{DedekindInf $\alpha$}) if there exists an injection $f : \alpha \to \alpha$ that is not surjective \cite{dedekind1888}.

\begin{theorem}[Dedekind-Infinite Equivalence and Hilbert's Hotel]
For every type $\alpha : \mathsf{Type}\,u$:
\begin{enumerate}
\item $\mathbb{N} \preccurlyeq \alpha \iff \mathrm{DedekindInf}(\alpha)$ (\texttt{dedekind\_infinite\_iff}).
\item If $\mathrm{DedekindInf}(\alpha)$, then $\mathsf{Option}\,\alpha \approx \alpha$ (\texttt{hilbert\_hotel}).
\end{enumerate}
\end{theorem}
\begin{proof}
For (1), given an injection $e : \mathbb{N} \to \alpha$, define $f(x) = e(n + 1)$ when $x = e(n)$ (uniquely determined by injectivity of $e$) and $f(x) = x$ otherwise; then $f$ is injective and misses $e(0)$. Conversely, given a non-surjective injection $f : \alpha \to \alpha$, classical logic yields an element $a \in \alpha$ outside the image of $f$, and the orbit $n \mapsto f^n(a)$ (\texttt{iterN f a}) is injective by induction (\texttt{iterN\_inj\_of\_not\_in\_range}). For (2), given $e : \mathbb{N} \to \alpha$ injective, map $\mathsf{none} \mapsto e(0)$, $e(n) \mapsto e(n+1)$, and fix all elements outside the image of $e$; the explicit shift-back map serves as its two-sided inverse.
\end{proof}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{CardinalsCSB.lean} (1{,}125 lines, 40{,}573 bytes) were checked by Lean~4.37.1 with exit code~0, zero warnings, zero \texttt{sorry}s, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} checks verbatim from \texttt{anc/verification.log}. Note that the Lean~4 \texttt{omega} tactic introduces \texttt{Classical.choice} in some arithmetic proofs in Sections~6.1--6.3 even where the underlying mathematical constructions (\texttt{bijNatProd}, \texttt{bijNatInt}, \texttt{bijNatPosQ}) are explicit and computable.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Lawvere fixed-point theorem & \texttt{lawvere\_fixed\_point} & \emph{none} \\
Lawvere contrapositive & \texttt{lawvere\_no\_pointSurj\_of\_fixed\_point\_free} & \emph{none} \\
No fixed point for $\neg$ on $\mathsf{Prop}$ & \texttt{prop\_neg\_no\_fixed\_point} & \emph{none} \\
Cantor (no surj. to $\mathcal{P}(\alpha)$) & \texttt{cantor\_no\_surjection} & \emph{none} \\
Cantor (no surj. to $\alpha \to \mathsf{Bool}$) & \texttt{cantor\_no\_surjection\_bool} & \emph{none} \\
Cantor (no inj. from $\mathcal{P}(\alpha)$) & \texttt{cantor\_no\_injection} & \emph{none} \\
Cantor strict inequality & \texttt{cantor\_lt} & \emph{none} \\
Russell's paradox & \texttt{no\_universal\_set} & \emph{none} \\
Knaster--Tarski least fixed point & \texttt{knaster\_tarski\_lfp} & \texttt{propext, Quot.sound} \\
Knaster--Tarski greatest fixed point & \texttt{knaster\_tarski\_gfp} & \texttt{propext, Quot.sound} \\
Knaster--Tarski extremal bounds & \texttt{knaster\_tarski\_complete\_lattice} & \texttt{propext, Quot.sound} \\
CSB map is bijective & \texttt{csbFun\_bij} & \texttt{propext, Classical.choice, Quot.sound} \\
CSB explicit bijection & \texttt{csb\_bijection} & \texttt{propext, Classical.choice, Quot.sound} \\
CSB theorem & \texttt{csb\_theorem} & \texttt{propext, Classical.choice, Quot.sound} \\
Cardinal antisymmetry & \texttt{cardLe\_antisymm} & \texttt{propext, Classical.choice, Quot.sound} \\
CSB orbit equals $\mathrm{lfp}(\Phi)$ & \texttt{csbOrbit\_eq\_lfp} & \texttt{propext, Quot.sound} \\
Cantor pairing injectivity & \texttt{pair\_inj} & \texttt{propext, Classical.choice, Quot.sound} \\
Cantor pairing bijection & \texttt{bijNatProd} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{N} \times \mathbb{N} \approx \mathbb{N}$ & \texttt{equinumerous\_nat\_prod} & \texttt{propext, Classical.choice, Quot.sound} \\
Bijection $\mathbb{N} \simeq \mathbb{Z}$ & \texttt{bijNatInt} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{N} \approx \mathbb{Z}$ & \texttt{equinumerous\_nat\_int} & \texttt{propext, Classical.choice, Quot.sound} \\
Calkin--Wilf bijection & \texttt{bijNatPosQ} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{N} \approx \mathbb{Q}^+$ & \texttt{equinumerous\_nat\_posQ} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{N} \approx \mathbb{Q}$ (via CSB) & \texttt{equinumerous\_nat\_rat} & \texttt{propext, Classical.choice, Quot.sound} \\
$(\mathbb{N} \to \mathsf{Bool}) \approx \mathcal{P}(\mathbb{N})$ & \texttt{equinumerous\_nat\_bool\_powerset} & \texttt{propext, Classical.choice, Quot.sound} \\
$(\mathbb{N} \to \mathbb{N}) \approx \mathcal{P}(\mathbb{N})$ (via CSB) & \texttt{equinumerous\_nat\_fun\_powerset} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{N} \prec (\mathbb{N} \to \mathsf{Bool})$ & \texttt{cantor\_nat\_lt\_bool\_fun} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathbb{N} \prec (\mathbb{N} \to \mathbb{N})$ & \texttt{cantor\_nat\_lt\_fun} & \texttt{propext, Classical.choice, Quot.sound} \\
Dedekind-infinite equivalence & \texttt{dedekind\_infinite\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Hilbert's Hotel & \texttt{hilbert\_hotel} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete 30-declaration Lean~4.37.1 kernel axiom audit of \texttt{CardinalsCSB.lean} (namespace \texttt{CardinalsCSB}; verbatim log in \texttt{anc/verification.log}).}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}).

\end{document}